\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,booktabs}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Crossing at maximum entropy in classical GHZ repetition},pdfauthor={Mack Grenfell},pdfsubject={Entropy inequalities, parallel repetition, additive combinatorics},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\G}{(\mathbb Z/4\mathbb Z)}
\newcommand{\F}{\mathbb F_2}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\T}{\mathcal T}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Crossing at maximum entropy\\in classical GHZ repetition\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
In $n$ parallel copies of the classical GHZ game, the probability of
winning every round is at most $2^{-99564n/551569}$. The argument
optimizes the entropy of a pair of samples that agree on two differences.
Exchanging one component between the samples and reversing the other
two components then gives an exact symmetry between two maximizing
laws. This supplies an extra constraint in a finite certificate of
Shannon inequalities. The proof also gives two information losses for
exchangeable zero-sum triples.\par
\endgroup

\section{The rate}
Three players see $u,v,u+v$ respectively, where $u,v$ are independent
uniform vectors in $\F^n$. Each returns an $n$-bit vector depending on
the entire local question. They win if the XOR of the answers is the
coordinatewise OR of $u,v$. Fixing any random coins suffices for
maximizing their success probability. Write $W_n$ for the largest
number of winning pairs among the $4^n$ possibilities.

\begin{theorem}\label{game}
For every $n\ge 1$,
\[
 W_n^{551569}\le 2^{1003574n},\qquad
 \rho=\lim_{n\to\infty}(W_n/4^n)^{1/n}
 \le 2^{-99564/551569}<0.882390702.
\]
\end{theorem}

Concatenation gives $W_{m+n}\ge W_mW_n$, so the limit exists and
equals the supremum. Braverman, Khot and Minzer \cite{bkm} proved
$\rho<1$. The constructions of Chandler \cite{chandler} and
Zong \cite{zong} give $\rho\ge\sqrt{3}/2=0.8660254\ldots$.
The gap remains open.

Use binary representatives to lift a question $u$ and its answer
$f(u)$ to $u+2f(u)\in\G^n$ as in \cite{bkm}. The three question
bits in any coordinate sum over the integers to twice the OR.
Thus a win means that the three lifted letters sum to zero.
Each player's letters form a \emph{section}, a set on which reduction
modulo two is injective. Equivalently, every letter is determined
by its double. We use this property separately for each support.

For comparison, the first two letters $a,b$ on a win are
determined by $a-b$. Indeed $2(a-b)=2(a+b)$ recovers $a+b$
by the third section, and adding and subtracting now gives $2a,2b$.
Hence a sum--difference estimate valid for all abelian groups
applies. For instance, the exponent $18237320364/10015618667$
in \cite{tir} gives $\rho<0.883247$. We use the three section
conditions again after taking conditional copies.

The entropy formulation appears in \cite{grenfell}. Our proof
applies an auxiliary inequality to three entries of a rectangle of
wins. The freedom to optimize the auxiliary law creates a symmetry
that need not hold on the rectangle. All logarithms are to base two.

\newpage
\section{An entropy-preserving crossing}

Take a random triple $T=(X,Y,Z)$ with finite support in an abelian
group. Define
\[
 Q=X-Y,\qquad K=(Q,X-Z),\qquad
 \Phi(T)=2H(T)-H(K)=H(T)+H(T\mid K).
\]
Fix the distributions of $(X,Y)$ and $(Q,Z)$ separately. Call this
the positive problem. The negative problem prescribes the law of
$(-Y,-X)$ in place of the first marginal, keeping the second.
In either problem draw $K$ once and take two conditionally independent
samples given $K$. Their joint entropy is $\Phi(T)$.

\begin{lemma}\label{cross}
There is a unique maximizer of $\Phi$ in each problem. The maxima are
equal. The following operation on the two samples at a maximizer gives
exactly the conditionally independent sampling law at the opposite
maximizer:
\begin{equation}\label{involution}
\big((x,y,z),(x+d,y+d,z+d)\big)
 \ \mapsto\
 \big((-y,-x,z+d),(-y-d,-x-d,z)\big).
\end{equation}
\end{lemma}

\begin{proof}
The two marginal constraints restrict all variables to finite sets.
The feasible polytopes are compact and nonempty, since
$(X,Y,Z)\mapsto(-Y,-X,Z)$ exchanges them. The conditional entropy
is concave in the joint law and the first term $H(T)$ is strictly
concave. This proves existence and uniqueness.

For any feasible law the two draws have the displayed form, since
the two differences agree. The crossing is an involution and
commutes with exchange of the draws. Its output triples $T'_1,T'_2$
have a common marginal $T'$ satisfying the opposite constraints.
Indeed, $Q$ is shared, so exchanging the two $Z$ entries preserves
the law of $(Q,Z)$. Their new shared key is $K'=(Q,-y-z-d)$.
It follows that
\begin{align*}
 \Phi(T)&=H(T'_1,T'_2)\\
        &=H(K')+2H(T'\mid K')-I(T'_1;T'_2\mid K')\\
        &=\Phi(T')-I(T'_1;T'_2\mid K').
\end{align*}
Applying this in both directions gives equality of the maxima.
At a maximizer the opposite marginal must maximize too, and the
conditional mutual information must vanish.
\end{proof}

Write $I_*(T)$ for the conditional mutual information in this proof.
For an arbitrary input $T$, its loss from the maximum of $\Phi$
is at least $I_*(T)$. At the maxima we may choose a fair orientation
and condition every entropy on that choice. Crossing reverses the
orientation. Hence the two-sample entropies averaged over orientations
are invariant under \eqref{involution}, even though crossing the
original samples could have changed their law.

\newpage
\section{Calculus for the certificates}\label{calc}

Each certificate at the end of the paper is an integer combination of
entropy inequalities and equalities. Here we give the rules in full.
The variables of a law are ordered letters of $\G^m$.
All calculations with coefficients are modulo four.
A displayed word is a row of coefficients with trailing zeros omitted.
For instance, in $(a,b,c,d,e)$ the word \texttt{10113} denotes
$a+c+d-e$. Commas join observations into a tuple.
Entropy always concerns the entire tuple across all $m$ coordinates.

\topic{Recovery}
For a row list, take its additive span in $\G^r$, where $r$ is
the number of variables. Whenever this span contains $2v$ for a
designated section row $v$, adjoin $v$ and take the span again.
Repeat until stable. This produces the smallest closed subgroup
containing the list. All the added observations are functions of
the original tuple, so the entropy is unchanged.
Write $H(D)$ for the entropy of the forms in a subgroup $D$.
The zero subgroup contributes zero. If an ordering or orientation
coin is in use, the entropy is conditional on it, and the section
containing a given form may depend on the coin.

\topic{Ordinary rows}
A line gives a positive multiplier, a law and two lists, with closed
subgroups $D,F$. Add the multiplier times
\begin{equation}\label{submod}
 H(D)+H(F)-H(D\cap F)-H(\cl(D+F))\ \ge\ 0 .
\end{equation}
The intersection is observable from either side. Conditioning on
it identifies this difference as conditional mutual information.
The intersection of closed subgroups is closed.
A \texttt{!} prefix on the second list instead requires $F\subseteq D$
and uses $H(D)-H(F)\ge0$.

\topic{Copy rows}
For each new law $L$ with parent $B$, sample the shared observations
$C$ once, then take two independent copies of $B$ conditional on $C$.
The tables below give the entire second copy. The first consists of
all but the last variable of $L$. In each case, agreement on $C$
determines the second copy up to the unique new variable shown.
Thus the copies together and the child tuple determine each other, and
a line marked \texttt{copy} adds the stated multiple of
\begin{equation}\label{copy}
 Z_L=H(L)+H(C)-2H(B)=0.
\end{equation}
The special rows marked \texttt{T} and \texttt{A} insert earlier
inequalities, with the final \texttt{0} indicating no extra conditioning.

\topic{Collecting terms}
Apply each listed symmetry to the rows by linear substitution.
Identify the entropies in the resulting orbit. Whenever all rows
of an orbit representative have final coefficient zero, drop it
and use the entropy of the projected rows in the parent, closing
again. Repeat up the parent chain. These rules need only preserve
entropy, even if other entropy identities remain undetected.

\topic{Replay}
For each nonzero closed subgroup use one formal variable per
orbit after all available parent reductions. For example, one can
enumerate an orbit by repeatedly inserting every image under every
generator until its size stabilizes. At most $4^5=1024$ rows are
available in any law. A concrete variable name can use the law letter
and the lexicographically least sorted row list in the orbit. If there
is a parent reduction, use the parent's name instead. For the tables
here the possible parent names agree. The separate identification of
two marginal entropies in the stationary calculation is described below.

\newpage
\section{The two auxiliary inequalities}

\begin{lemma}\label{three}
For letters $a,b,c$ each supported on a section, put $u=b-a$, $v=c-a$.
Then
\begin{equation}\label{triple}
\begin{aligned}
 \T(a,b,c)={}&30H(a)+18[H(b)+H(c)]-5[H(a,b)+H(a,c)]\\
 &+6[H(u)+H(v)]-50H(a,b,c)\\
 &+12H(b+c-a)+28H(u,v)\ \ge\ 0 .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Order $b,c$ by a fair coin and condition all entropies on it.
The expression is symmetric in $b,c$. Use the variables $a,b,c,d,e$
in that order, starting at $B=(a,b,c)$ and extending by one at a time.
\[
\begin{array}{cccl}
 \toprule
 \text{Law}&\text{Parent}&\text{Shared}&\text{Second copy}\\
 \midrule
 L&B&b-a,c-a&(a+d,b+d,c+d)\\
 M&L&b,c-a,a+d&(a+e,b,c+e,d-e)\\
 \bottomrule
\end{array}
\]
The recoverable forms are $a,b,c$ and all their images in the copies.
Thus $L$ adds $a+d,b+d,c+d$ and $M$ adds $a+e,c+e,b+d-e$.
Exchange the two draws in each new law. This substitutes the displayed
second copy for the first and negates the last variable.
The swap of $b,c$ also preserves the averaged entropies at $B,L$,
since it permutes the first shared data. Applying Section~\ref{calc}
to the 24 lines of the base certificate gives exactly \eqref{triple}.
For example, the first line uses $222,311$ against $222,331$.
These observe $2(a+b+c)$ together with $b+c-a$ and $c-a-b$
respectively. Their joint observation recovers $2b$, hence $b$.
\end{proof}

\begin{lemma}\label{aux}
Let $X,Y,Z,Q=X-Y$ each be supported on a section.
The following expression satisfies $\mathcal A\ge275I_*(X,Y,Z)$:
\begin{equation}\label{a}
\begin{aligned}
 \mathcal A={}&281[H(X)+H(Y)]+72H(Q)-38H(X,Y)\\
 &+272H(Z)+92H(Q-Z)-73H(2Q+2Z)\\
 &+67H(Q,Z)-67H(Q+Z)-275\Phi(X,Y,Z).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
All terms except $\Phi$ are fixed across both feasible sets
when grouped as displayed. Each section hypothesis persists, since
the two fixed marginals control all four supports, and negation
preserves sections. By Lemma~\ref{cross}, it suffices to prove
$\mathcal A\ge0$ averaged over the two maximizers.

Use $T,U,V$ in place of $B,L,M$ and $x,y,z$ in place of $a,b,c$
in the table. Designate also $y-x$ in all three laws and $y-x-e$
in $V$ by taking the second copy. We may exchange the two draws at
$U$ and at $V$. Omit the $b,c$ symmetry. Instead $H(x)=H(y)$ at
$T$ after averaging over orientations. In $U$ use the additional
symmetry
\[
 (x,y,z,d)\mapsto(-y,-x,z+d,-d)
\]
from Lemma~\ref{cross}, since the shared data are the negatives of
the key. In the stationary certificate the \texttt{T} line inserts
$\T(x,z,y)$ from \eqref{triple}, valid in each orientation.
The 43 lines sum by Section~\ref{calc} to \eqref{a}.
\end{proof}

\newpage
\section{The rectangle of winning plays}

Let $(a,b,-a-b)$ be exchangeable on one section. Write
$h=H(a)$ and $j=H(a,b)$. Use the following copies, beginning
with $E=(a,b)$ and ordered variables $a,b,c,d,e$. The final two
rows give separate extensions of $G$.
\[
\begin{array}{cccl}
\toprule
\text{Law}&\text{Parent}&\text{Shared}&\text{Second copy}\\
\midrule
 S&E&a&(a,c)\\
 G&S&b,c&(a+d,b,c)\\
 P&G&b,a+c,a+d&(a+e,b,c-e,d-e)\\
 R&G&a,d,b+c&(a,b+e,c-e,d)\\
\bottomrule
\end{array}
\]
The rectangle and its first resampling follow the Q8 construction of
Tiruviluamala \cite{tir}. Such conditional copies also enter
sum--difference bounds \cite{farnamfar}. Here the two rows $a,a+d$
of $G$ meet the two columns $b,c$ in four pairs with law $E$.
This supplies the extra section forms needed for Lemma~\ref{aux}.

\topic{Forms and symmetries}
Use $a,b,a+b$ at $E$ and all images in the successive copies.
The extra forms at $S$ are $c,a+c$. At $G$ add $a+d,a+b+d,a+c+d$.
At $P$ add $a+e,c-e,a+b+e,a+c+d-e$.
At $R$ add $b+e,c-e$ and each of their four sums with a row.

At $E$ permute the three roles. At $S$ exchange $b,c$ or send
$b$ to $-a-b$ alone, since $b,c$ are independent given $a$.
At $G$ swap the two rows or the two columns.
At $P$ exchange the two draws. At $R$ use all four operations
\[
\begin{array}{rl}
 (b,c,e)&\mapsto(b+e,c-e,-e),\\
 (b,c,e)&\mapsto(c,b,-e),\\
 (a,d)&\mapsto(a+d,-d),\\
 e&\mapsto c-b-e .
\end{array}
\]
The first exchanges draws. The next two apply the same column or
row swap to both draws, with a common bijective change of shared data.
The last exchanges columns in the second draw alone, fixing the
shared data pointwise. Conditional independence justifies each use.

\topic{The extra row}
In $G$ take
\[
             (X,Y,Z)=(a+c,\ a,\ -a-b-d),\qquad Q=c .
\]
These are section letters. Thus the game certificate can insert
$16\mathcal A$ at this triple, denoted by its \texttt{A} line.
The sampling of Lemma~\ref{cross} takes place in this auxiliary
problem. No crossing symmetry of the original rectangle is assumed.

\newpage
\section{Summation and the rate bound}

Using the rules of Section~\ref{calc}, the 93 lines in the game
certificate give the identity
\begin{align*}
 2007148h-1103138j
   &= \sum_i w_i s_i+16\mathcal A+559578Z_S\\
   &\quad+279789Z_G+95356Z_P+29150Z_R ,
\end{align*}
where $w_i s_i$ are the ordinary rows including monotonicity.
In particular the row \texttt{306218 S 01 001} contributes
$306218 I(b;c)$, since the two spans have trivial intersection.
Using Lemma~\ref{aux} and dividing by two gives
\[
 \boxed{551569 j+153109 I(b;c)+2200 I_*(a+c,a,-a-b-d)
          \le 1003574h.}
\]
Both information terms must therefore be $o(h)$ along any sequence
of such laws with $h>0$ and $j/h\to 1003574/551569$.

\begin{proof}[Proof of Theorem~\ref{game}]
Take $k$ independent uniformly chosen wins of a strategy with
$W>0$ wins. Concatenate the $k$ letters of each player. Append
respectively the two-coordinate tags $(1,0),(0,1),(3,3)$ in
$\G^2$, then uniformly permute the three tagged letters.
They sum to zero and form an exchangeable triple on one section,
since the tags have distinct parities. A pair reveals the
permutation and recovers the third letter. Thus
\[
       j=k\log W+\log 6,\qquad h\le kn+\log 3 .
\]
Discard the two nonnegative terms, divide by $k$ and let
$k\to\infty$. We get $551569\log W\le1003574n$. Dividing the
bound for $W_n$ by $4^n$ gives the asserted exponent.
\end{proof}

\noindent{\footnotesize OpenAI Codex developed the mathematics and wrote this preprint under Mack Grenfell's direction. Two programs checked the certificates. Lean checked the linear implications with the entropy rows as hypotheses and selected coordinate identities. No human verification or peer review is claimed.}

\newpage
\appendix
\section{Base and stationary certificates}

Read the columns from top to bottom, left before right. The law
letters on this page refer to Section~4, those on the next to Section~5.
An observation is a list of words separated by commas.
Trailing zero coefficients in a word have no effect.
\par\bigskip
\noindent
\begin{minipage}[t]{.469\linewidth}
{\small\bfseries Base\par}
\fontsize{7.9}{11.4}\selectfont
\begin{verbatim}
12 B 222,311 222,331
12 L 2022 2222
12 L 222,2202 2202,1101
4 L 2,02,0002 2,002,0002
12 L 22,002,31 222,0202,131
12 L 2,0202 02,2002
4 M 2 30103
26 M 2002 002
6 M 0202 22002,31003
6 M 22,31 10011
2 M 2,0002 00202,2002
2 M 2,0002 30103,1001
4 M 00003,10001,00101 2,002,0002
6 M 00003,1001,01013 22,202,2002
2 M 00003,10001,1001,00101 00003,1001,01013,0011
6 M 00003,10001,1001,00101 10001,01,0101,001
4 M 1,00101 30101,01013
6 M 10011,10001 10011,0101
2 M 00003,1001,0011 1001,1,00101
4 M 1,01013,00101 00003,1001,01013,0011
6 M 10001,01,0101 10001,001,0011
4 M 10001 001
28 L copy
12 M copy
\end{verbatim}
\medskip
\small
\textbf{Reading the first line.}
Let $v=b+c-a$ and $w=c-a-b$.
The two groups are cyclic of order
four, generated by $v$ and $w$.
Their intersection consists of zero
and $2v=2w$. Together they give
$v-w=2b$, which recovers $b$.
Subtracting $b$ from $v$ recovers
$c-a$. Thus this line contributes
\[
\begin{aligned}
 &12\big[H(v)+H(w)\\
 &\quad{}-H(2v)-H(b,c-a)\big].
\end{aligned}
\]
Every entropy here is conditional
on the ordering coin.
\end{minipage}\hfill
\begin{minipage}[t]{.469\linewidth}
{\small\bfseries Stationary\par}
\fontsize{7.9}{11.4}\selectfont
\begin{verbatim}
233 U copy
80 V copy
7 V 2 30103
40 V 0202 22002,31003
40 V 22,31 10011
33 V 2,0002 00202,2002
33 V 2,0002 30103,1001
7 V 00003,10001,00101 2,002,0002
40 V 00003,1001,01013 22,202,2002
33 V 00003,10001,1001,00101 00003,1001,01013,0011
40 V 00003,10001,1001,00101 10001,01,0101,001
7 V 1,00101 30101,01013
40 V 10011,10001 10011,0101
33 V 00003,1001,0011 1001,1,00101
7 V 1,01013,00101 00003,1001,01013,0011
40 V 10001,01,0101 10001,001,0011
7 V 10001 001
1 U T 1,001,01 0
7 U 31,101,0001 !31,101,0002
167 T 01 001
146 U 1 0101
7 U 222 0011
67 T 1 022
73 U 2202 0011
7 T 1,01 31,202
67 T 31,001 1,031
66 T 311 331
14 U 311 222,0011
6 U 1,001 301,1001
67 T 1,022 031
67 U 01,001 031,0101
7 U 31,202 31,0002
7 U 1,01,001 31,101,0002
66 U 01,301 331,1101
7 T 31,101 31,301
7 U 31,301 31,202,0002
66 U 1,0101 01,1001
14 U 1,0101 001,3101
66 U 001,2202 1101
7 U 3101 1301
66 U 1,01,0001 1,001,0001
7 U 31,202,0002 31,0001
7 U 31,301,0002 31,202,0001
\end{verbatim}
\end{minipage}

\medskip\noindent
An alternative check uses the common kernel in $\G^r$ of the
observation rows. To recover a section row $v$, intersect the kernel
with $\ker v$ whenever the kernel lies in $\ker(2v)$. In
\eqref{submod} use the sum of the two kernels for the common
observation and their intersection for the joint one.
This works because two inputs are indistinguishable exactly when
their difference belongs to the kernel in every coordinate.

\newpage
\section{Game certificate}

The first four rows are copy equalities. The \texttt{A} line in
the right column uses $X=a+c$, $Y=a$ and $Z=-a-b-d$.
The sum of both columns is $2007148h-1103138j$.
\par\bigskip
\noindent
\begin{minipage}[t]{.469\linewidth}
{\small\bfseries Rows 1--47\par}
\fontsize{7.9}{11.4}\selectfont
\begin{verbatim}
559578 S copy
279789 G copy
95356 P copy
29150 R copy
6600 R 01,101,0001,00001 !111,0201,02001
6600 R 1,031,0001,02001 !031,2001,22001
2200 R 1,01,001,0001,00001 !1,031,0001,02001
6600 R 1,01,001,0001,00001 !311,0201,02001
47678 P 11 10001
47678 P 1011 00301
41800 R 01 11001
13200 R 11 11011
14426 P 02002 11001
47678 P 20022 30331
6600 R 00022 11011
47678 P 01,1001 1001,00002
47678 P 01,1001,20001 222,1001,22001
6600 R 02001 20201
47678 P 001,1001,00001 01,1001,00001
16626 P 0002 02002
4400 R 031,1101,12001 1,031,02001
8800 R 0202 22222
16626 P 1,0001 2001,02002
16626 P 1,0001 1001,02002
6600 R 22011 20231
6600 R 1,01,00001 01,1001,00001
6600 R 1,01,00001 11,1011,00001
3300 R 1,0101,01001 1,0101,00301
16626 P 2001 0002,02002
47678 P 11,001,1001,00001 01,101,1001,20001
6600 R 1,02001 1001,02001
47678 P 222,12031 1001,22001
2200 R 1,01,001,00001 1,031,0001,02001
2475 R 1,01,001,00001 01,001,1001,00001
31052 P 1,01,0001 1,01,00001
1650 R 01,101,00001 11,001,00001
3300 R 01,101,00001 1,011,02001
47678 P 12031 30231
6600 R 01,0002,00001 0001,00001
3300 R 01,0001,10001 01,0001,30301
2475 R 01,001,0002 01,001,00001
2200 R 031,12001 231,12001
6600 R 11,0001,00001 001,0001,00001
6600 R 11,0001,00001 222,2201,22001
4400 R 2121,30201 2121,11101
2475 R 1,01,001,0001 01,001,0001,00001
2475 R 01,001,0001 01,001,0002,00001
\end{verbatim}
\end{minipage}\hfill
\begin{minipage}[t]{.469\linewidth}
{\small\bfseries Rows 48--93\par}
\fontsize{7.9}{11.4}\selectfont
\begin{verbatim}
6600 R 111,0201,02001 311,0201,02001
16626 P 1,0001,01001 11,1001,10001
6600 R 1,022,0001,02001 031,2001,22001
1650 R 111,00002 111,20002
31052 P 1,01001 11,10001
1650 R 111,02001 111,22001
47678 P 001,30031 1011,00301
47678 P 1,01,0001,00001 01,001,1001,00001
47678 P 01,1001,00002 1001,21001
6600 R 0002,00001 0002,02001
47678 P 222,1001,00001 222,1001,33101
31052 P 1001,02002 21001
6600 R 1,01,0001,00001 01,101,0001,10001
6600 R 1,01,0001,00001 1,01,0011,00301
13200 R 00002 20002
1650 R 1,011,00002 111,00001
13200 R 1,00002 12001
6600 R 01,00001 222,02001
2200 R 01,10001 022,12001
19800 R 01,10001 11,30001
6600 R 11,00001 0002,22001
6600 R 11,00011 0222,22011
6600 R 11,00011 1101,11001
8800 R 1011,20002 12001
47678 P 111,1001,22001 331,1001,00001
6600 R 1,0001,02001 022,2001,22001
47678 P 222,1001,00002 1001,00001
6600 R 0002,00002 02001
6600 R 2001,22001 2201,22001
16 G A 101,1,3303 0
306218 S 01 001
185212 G 1 1101
58546 S 01 022
1100 G 222 1101
85456 G 0202 1011
86378 G 01,101 131,1101
58300 S 011 211
178 G 111 222,1011
29150 G 1,011 011,1001
94256 G 1,0101 11,1001
3300 G 01,0002 2101
86378 G 101,0202 2101
4578 G 2101 2121
33252 G 1,01,0001 1,001,0001
3300 G 01,0001 01,2001
178 G 001,2101 101,0101
\end{verbatim}
\end{minipage}
\end{document}